\documentclass[12pt,reqno,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype,graphicx,xcolor}
\usepackage[a4paper,margin=28mm,top=28mm,bottom=29mm,headsep=13pt]{geometry}
\usepackage[hidelinks,pdfauthor={D. Corradetti},pdftitle={Seven Steps to Infinity. Prime Circles and the Okubo Algebra on E8}]{hyperref}
\definecolor{blueink}{gray}{0.03}
\definecolor{amber}{gray}{0.10}
\definecolor{teal}{gray}{0.02}
\newcommand{\bcol}[1]{{\color{blueink}#1}}
\newcommand{\gcol}[1]{{\color{amber}#1}}
\newcommand{\ecol}[1]{{\color{teal}#1}}
\newcommand{\Z}{\mathbb Z}

\newcommand{\F}{\mathbb F}
\newcommand{\one}{\mathbf 1}\newcommand{\la}{\Lambda}
\newcommand{\Pt}{\mathcal P}
\newcommand{\Sh}{\mathcal H}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\textcolor{blueink}{arXiv:#1}}}
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{remark}
\numberwithin{equation}{section}
\newcommand{\plate}[3]{\par\medskip\begingroup\centering
\includegraphics[width=#1\linewidth]{#2.pdf}\par\smallskip
\refstepcounter{figure}\begin{minipage}{.965\linewidth}\small
\textsc{Figure \thefigure.}\enspace\itshape #3\end{minipage}\par\endgroup\medskip}
\title[Seven steps to infinity]{\Large Seven steps to infinity\\[5pt]
\normalsize Prime circles and the Okubo algebra on $E_8$}
\author{D. Corradetti}
\address{Grupo de F\'\i sica Matem\'atica, Instituto Superior T\'ecnico, Av. Rovisco Pais, 1049-001 Lisboa, Portugal}
\email{danielecorradetti@tecnico.ulisboa.pt}
\address{Departamento de Matem\'atica, Universidade do Algarve, Campus de Gambelas, 8005-139 Faro, Portugal}
\email{a55499@ualg.pt}
\subjclass[2020]{17A75, 11H56, 05B25, 47B37}
\keywords{Okubo algebra, $E_8$ lattice, affine plane, weighted shifts}
\begin{document}
\begin{abstract}
Two prime circles give us a wave labelled $6$. Where is $5$? On the $E_8$ lattice the same two vectors give both answers, one by the Okubo product and the other by Pythagoras. We then ask how often one can add a unit vector at right angles, using only the twelve integral Okubo idempotents. Every walk stops within seven steps. Yet every shell admits an exit. Averaging after each step gives a weighted shift whose normalisation is the ordinary successor. There is a second infinity in this picture. Fix any seven legal moves in their order. Their possible starting points form a whole lattice line, and their starting levels are precisely $1+3k^2$.
\end{abstract}
\maketitle\vspace{-1.15em}
\section{Two and three}
Two hands turn on two clock faces. Give the first hand angular speed $\log 2$ and the second $\log 3$. Attach the second clock to the first hand, so that its face turns with the hand carrying it. The direction of the second hand, seen from the room, turns at speed
\[
  \bcol{\log 2}+\gcol{\log 3}=\ecol{\log 6}.
\]
It is easy to see the six. It is remarkably hard to see the five.

The question comes from the circles of the primes. In the scaling space of Connes and Consani \cite{CC}, a prime $p$ has a periodic orbit of length $T_p=\log p$. We have used this length as an angular speed on a \emph{second} clock, as in the Bohr description of Dirichlet series \cite{DS}. A full turn on this clock takes $2\pi/T_p$.

\plate{.86}{two-arrows}{The same two labels. On the left we multiply phases. On the right we put two arrows at right angles and measure the squares on their sides.}

In going from left to right we changed the meaning of an arrow. Could the \emph{same} pair of arrows in a single space give both answers?

We shall try this on a square of nine points. The difficulty comes a little later, when we try to add \emph{one} again and again.
\newpage

\section{A square of nine points}
Write a real number at each of the nine points of $\Pt=\F_3^2$, keeping the total zero. Eight entries are free. We use the ordinary scalar product $B(x,y)=\sum_{p\in\Pt}x_p y_p$ and measure the level of a board by
\begin{equation}\label{q}
 q(x)=\tfrac12 B(x,x),\qquad q(x+y)=q(x)+q(y)+B(x,y).
\end{equation}
Thus a root, of ordinary squared length two, has level one. Throughout, the length in our pictures is $\sqrt{q}$.

Start with the integral boards of sum zero, which form $A_8$. For any set $U$ of three points, allow also the board
\begin{equation}\label{e}
 e_U=\one_U-\tfrac13\one .
\end{equation}
All these boards differ by integral boards, and $3e_U$ is integral. They enlarge $A_8$ to the usual index-three overlattice $\la=E_8$ \cite{Nine}. Equivalently, the entries of $3x$ are integers congruent to each other modulo three, with sum zero. Since $q(e_U)=1$ and $B(x,e_U)=\sum_{p\in U}x_p$ for a board $x$, the level is integral on $\la$.

\plate{.90}{nine-points}{A horizontal and a vertical line meet once. Two parallel lines have no common point. On the right are the two patterns attached to the middle row, one even and one odd about the centre.}

\subsection*{Where Okubo enters}
A line consists of three points, with coordinates read modulo three. There are four directions and three lines in each direction. For lines $L,M$,
\begin{equation}\label{meet}
 B(e_L,e_M)=|L\cap M|-1 .
\end{equation}
Consequently lines that cross on the board give perpendicular vectors in eight dimensions. The three vectors of a parallel class sum to zero. They make angles of $120^\circ$ and span a plane. The four planes are mutually perpendicular.

What singles out these twelve vectors among the $240$ roots? They are precisely the nonzero integral solutions of $e\star e=e$ for the compact Okubo product \cite{CM,Nine}. To specify the convention, take $c(0)=1$, $c(1)=-1$, $c(2)=0$ and put
\begin{equation}\label{area}
 B(x\star y,z)=\tfrac13\sum_{p,s,t\in\Pt}
   c\big(\det(s-p,t-p)\big)\,x_p y_s z_t .
\end{equation}
The determinant is taken in $\F_3$. We use the composition theorem of \cite[Thm.~2]{Nine}, in the form
\begin{equation}\label{comp}
 x,y\in\la\quad\Longrightarrow\quad x\star y\in\la,\qquad
 q(x\star y)=q(x)q(y).
\end{equation}
From here on, everything about the walks follows from the twelve lines.
\newpage

\subsection*{Four squares, twice}
Choose the centre $O$ as origin. The eight other points come in four opposite pairs $\{\pm v_i\}$. Each pair gives a line through $O$ and an arrow across it. Write
\[
 a_i=e_{\{O,v_i,-v_i\}},\qquad b_i=\delta_{v_i}-\delta_{-v_i}.
\]
Here $\delta_p$ places a single $1$ at $p$. The four $a_i$ are perpendicular by \eqref{meet}. The four $b_i$ are perpendicular because their supports are disjoint. A half turn about $O$ fixes the first four and negates the other four. Thus every $a_i$ is perpendicular to every $b_j$. All eight have level one.

Take $v_1=(1,0)$, $v_2=(0,1)$, $v_3=(1,1)$, $v_4=(1,2)$. We can now keep our promise about two and three. Set
\[
 \bcol{x=a_1+a_2},\qquad \gcol{y=b_1+b_2+b_3}.
\]
Their sum has five perpendicular unit components. For the product we need only six entries of \eqref{area}.
\begin{center}
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}c@{\qquad}ccc@{}}\toprule
$\star$ & $\gcol{b_1}$ & $\gcol{b_2}$ & $\gcol{b_3}$\\\midrule
$\bcol{a_1}$ &$-b_1$&$b_4$&$-b_2$\\
$\bcol{a_2}$ &$-b_3$&$-b_2$&$-b_4$\\\bottomrule
\end{tabular}
\end{center}
The two copies of $b_4$ cancel. The two copies of $-b_2$ agree. Hence
\begin{equation}\label{56}
 \begin{aligned}
 q(x+y)&=1+1+1+1+1=\bcol{5},\\
 q(x\star y)&=q(-b_1-2b_2-b_3)=1+4+1=\gcol{6}.
 \end{aligned}
\end{equation}
Reversing the factors gives $-2b_1-b_2-b_3$. Even the order of multiplication, visible on the board, has disappeared from the level.

\begin{prop}\label{two}
For any nonnegative integers $m,n$ there are boards $x,y$ of levels $m,n$ with
$q(x+y)=m+n$ and $q(x\star y)=mn$. Multiplication on either side by a board of positive level $k$ carries the whole right triangle to a similar one, with all levels multiplied by $k$.
\end{prop}
\begin{proof}
By Lagrange's four-square theorem write $m=\sum u_i^2$ and $n=\sum w_i^2$, allowing zeros. Take $x=\sum u_i a_i$ and $y=\sum w_i b_i$. Equations \eqref{q} and \eqref{comp} give the two claims about levels. Polarising \eqref{comp} gives
\[
 B(z\star x,z\star y)=q(z)B(x,y).
\]
Bilinearity gives $z\star(x+y)=z\star x+z\star y$. The same proof works on the right.
\end{proof}
This is distributivity seen in a drawing. The two legs remain perpendicular and the long side goes with them. No reassociation of three factors has been used.

One may choose a representative of each integer in the even space for the first input and another in the odd space for the second. Using the same representative in both positions would already fail at $1+1$, since $q(2x_1)=4$.

There is a small bonus. The sum remembers its two inputs. If $\iota$ is the half turn and $v=x+y$, then
\[
  x=\tfrac12(v+\iota v),\qquad y=\tfrac12(v-\iota v).
\]
The product is odd. The half turn preserves the determinant in \eqref{area}, and hence $\iota(x\star y)=x\star(-y)$.
\newpage

\section{How many times can we add one?}
There is a game one can play on paper. Put $+1$ and $-1$ on two different points and zeros everywhere else. Choose a line whose entries add up to zero. Add $2/3$ at its three points and subtract $1/3$ at each of the six others. Repeat as long as possible.

The rule makes sense starting at any $x\in\la$. Call the sum along a line its \emph{reading}, $s_L(x)=B(x,e_L)$. A legal move adds the idempotent $e_L$ at right angles. By \eqref{q},
\begin{equation}\label{move}
 x\longmapsto x+e_L,\qquad s_L(x)=0,\qquad q(x+e_L)=q(x)+1.
\end{equation}

\begin{thm}[Seven steps]\label{seven}
Every legal walk on $\la$ has length at most seven. The bound is attained starting at $\delta_P-\delta_Q$ for any two distinct points.
\end{thm}
\begin{proof}
Watch just one parallel class. Its three readings sum to zero. A move in any other class leaves all three unchanged by \eqref{meet}. A move in this class adds two to the chosen reading and subtracts one from each of the others. Up to the order of the lines the first move is
\[
 (\ecol{0},t,-t)\ \longrightarrow\ (2,t-1,-t-1).
\]
A second move is possible only for $t=\pm1$. Reordering the last two lines if necessary, the entire two-step history is
\begin{equation}\label{twohistory}
 (\ecol{0},1,-1)\ \longrightarrow\ (2,\ecol{0},-2)\
 \longrightarrow\ (1,2,-3).
\end{equation}
There is no third move.

Why can we not take two steps in each of the four classes? Square the readings and sum over all lines. A point occurs on four lines and a pair of different points on exactly one. Since the total on the board vanishes,
\begin{equation}\label{energy}
 \sum_L s_L(x)^2=4\sum_p x_p^2+\sum_{p\ne t}x_px_t
 =3\sum_p x_p^2=6q(x).
\end{equation}
Each class allowing two steps contributes $0^2+1^2+(-1)^2=2$. Four such classes would give initial level $8/6=4/3$, impossible in $\la$.

Now place the two marks at $P,Q$. Three classes separate them. In each, take the line missing both marks and then the line through $P$. The class of $PQ$ reads $(0,0,0)$ and gives one more move. Thus $2+2+2+1=7$.
\end{proof}

\plate{.85}{seven-lines}{One walk from level $1$ to level $8$. The original marks are shown throughout. In the first three panels take the heavy solid line, then the dashed one. Finish on the middle row. Diagonals wrap around the board.}
\newpage

\section{The eighth direction}
We have run out of moves. Keep the seven lines in their prescribed order and ask a different question. \emph{Where else could we have started?}

In Figure~3, add one to every entry of the top row and subtract one from every entry of the bottom row. The last move, along the middle row, sees no change. Each of the other six lines meets both outside rows exactly once. It gains one and loses one. All seven moves still work.

\begin{thm}\label{line}
Fix any ordered sequence of seven lines which is legal somewhere. Its possible starts form exactly one affine lattice line
\begin{equation}\label{progression}
 x_k=x_0+k r,\quad k\in\Z,\qquad
 q(x_0)=1,\quad q(r)=3,\quad B(x_0,r)=0 .
\end{equation}
In particular the possible starting levels are precisely $1+3k^2$.
\end{thm}
\begin{proof}
Three classes are used twice and one just once. Denote by $L$ the single move in the latter class and by $M,N$ its two parallels. Put $r=e_M-e_N=\one_M-\one_N$. It has level three and is perpendicular to all seven moves.

By \eqref{twohistory}, in each double class the initial readings, listed in the order first used, second used, unused, must be $(0,1,-1)$. The last class reads $(0,t,-t)$ in the order $L,M,N$. All readings are integers. Equation \eqref{energy} gives
\[
 q(x)=1+t^2/3 .
\]
Integrality forces $t=3k$. The readings of $r$ in the last class are $(0,3,-3)$. Subtracting $kr$ therefore gives a start $x_0$ with zero readings in that class. It is perpendicular to $r$. Its other readings were fixed by the order of the moves, so \eqref{energy} applied to a difference proves uniqueness. Conversely every integral translate by $r$ leaves all seven tests unchanged, even after the preceding moves have been made.
\end{proof}

\plate{.93}{progression}{All starts for a single ordered walk. Subtract the central level and divide by the level of one jump. The squares appear.}

For the walk of Figure~3 one can see the entire line in a single board,
\[
 x_k=\begin{pmatrix}
 k&k&k\\ 0&1&-1\\ -k&-k&-k
 \end{pmatrix},\qquad q(x_k)=\tfrac12(6k^2+2).
\]
The seven move vectors are linearly independent. Each double class spans its own plane and the remaining move spans a line in the fourth plane. Their common perpendicular has dimension one. We have found its primitive integral direction $r$ without choosing coordinates in eight-dimensional space. Only its sign is free.
\newpage

\subsection*{Counting the walks}
The line in Theorem~\ref{line} allows us to count walks of maximal length on every shell by counting them once on the smallest positive shell. Let $\la_n=\{x\in\la:q(x)=n\}$. Write $C_7(n)$ for the number of ordered legal walks of length seven starting anywhere on $\la_n$. We count different orders separately, even if they have the same endpoints.

\begin{cor}\label{theta}
For $|u|<1$ the generating function of the longest walks is
\begin{equation}\label{thetaeq}
 \sum_{n\ge0}C_7(n)u^n=408\,240\,u\sum_{k\in\Z}u^{3k^2}.
\end{equation}
\end{cor}
\begin{proof}
The $240$ roots are the $72$ differences $\delta_P-\delta_Q$ with $P\ne Q$ and the $168$ boards $\pm e_U$ with $|U|=3$ \cite{Nine}. Each triple of readings sums to zero. At level one its sum of squares is at most six by \eqref{energy}, so the only possibilities, up to permutations and overall sign, are
\[
 (0,0,0),\qquad (0,1,-1),\qquad (2,-1,-1).
\]
The last possibility uses up the entire allowance of six and identifies the root as $\pm e_L$ by \eqref{meet} and \eqref{energy}. This accounts for $24$ roots. Each of the remaining $216$ has three double classes and one class of zeros. The three pairs of moves are forced within their classes, and the single move has three choices. The four lists can be interleaved freely. Hence the number of ordered sequences at level one is
\begin{equation}\label{count}
 (240-24)\cdot 3\cdot\frac{7!}{2!\,2!\,2!}=408\,240 .
\end{equation}
Each such sequence occurs on exactly one line of starts, with one central start at level one and two at every level $1+3k^2$ for $k>0$.
\end{proof}

\subsection*{The prime periods return}
There is a direct way to read a Dirichlet series from these walks. Omit the centre of each line and measure the excess of the starting level over one in units of $q(r)=3$. For $\Re s>1/2$ we obtain
\begin{equation}\label{dir}
 \frac{1}{816\,480}\sum_{n>1} C_7(n)
     \left(\frac{n-1}{3}\right)^{-s}
 =\zeta(2s)
 =\prod_p\frac{1}{1-e^{-2sT_p}} ,
 \qquad T_p=\log p .
\end{equation}
The two signs of every nonzero $k$ explain the normalising factor $2\cdot408\,240$. The factor two in the period comes from the square. A jump number $p$ contributes the excess $p^2$, hence the logarithmic length $2\log p$.

The geometry explains the squares and their constant multiplicity. The final equality in \eqref{dir} is Euler's product, using unique factorisation. In particular \eqref{dir} gives no independent construction of the primes.
\newpage

\section{How to go on after seven steps}
Let us return to the last board of Figure~3. Its level is eight and all its lines are blocked. Now consider a different board of exactly the same level,
\[
 y=2b_1+2b_2,\qquad q(y)=4+4=8 .
\]
Each of the four lines through the centre is perpendicular to $y$. Any one of them takes us to level nine. What we lost at the end of the walk was a direction in which to move from \emph{that particular board}.

\begin{thm}\label{shift}
The operator of legal moves is nilpotent of index eight. Compressed to functions constant on each shell, it is a weighted shift with strictly positive weights. Its polar isometry is the unilateral shift.
\end{thm}
\begin{proof}
Use the orthonormal basis $X^x$, $x\in\la$, of $\ell^2(\la)$. Put
\begin{equation}\label{A}
 A X^x=\sum_{L:\,s_L(x)=0}X^{x+e_L},\qquad
 h_n=\frac1{\sqrt{d_n}}\sum_{x\in\la_n}X^x,\quad d_n=|\la_n|.
\end{equation}
Each line gives a translation restricted to a subset of the basis, so $\|A\|\le12$. Coefficients of $A^j$ count ordered walks, with no cancellation. Theorem~\ref{seven} gives $A^8=0$ and $A^7\ne0$.

Let $P$ denote the orthogonal projection onto the closed span $\Sh$ of the $h_n$, $n\ge0$. This replaces coefficients on each shell by their mean. Since a move raises the level by one, the compression $W=PA|_{\Sh}$ satisfies
\begin{equation}\label{weight}
 W h_n=w_n h_{n+1},\qquad
 w_n=\frac{\#\{(x,L):x\in\la_n,\ s_L(x)=0\}}{\sqrt{d_n d_{n+1}}}.
\end{equation}
For every $n$ the four-square theorem supplies $y=\sum u_i b_i$ of level $n$. All four $a_i$ give legal moves from $y$. Thus every shell exists, every $w_n$ is positive, and $|W|h_n=w_nh_n$. In the polar decomposition $W=S|W|$ the isometry is therefore $Sh_n=h_{n+1}$.
\end{proof}

The order of the operations matters. In $PA^8P$ we ask a single board to survive eight steps. In $(PAP)^8$ the arrival of each step is spread over a whole shell before we move again. The former operator vanishes. The latter is nonzero on every $h_n$.

\subsection*{The right angle as a resonance}
View $X^x$ as a character on the dual torus of $\la$, so $X^xX^y=X^{x+y}$. Let $N X^x=q(x)X^x$, and let $M$ multiply by $\sum_L X^{e_L}$. On finite sums,
\begin{equation}\label{fourier}
 A=\frac1{2\pi}\int_0^{2\pi} e^{-it}\, e^{itN} M e^{-itN}\,dt .
\end{equation}
Indeed, the phase for line $L$ is $t(q(x+e_L)-q(x)-1)=t\,s_L(x)$. One full turn removes every nonzero integer frequency. The surviving terms are precisely the right angles.
\newpage

\section{What the circles remember}
On the product of prime circles consider the characters
\[
 \chi_n(z)=\prod_p z_p^{v_p(n)},\qquad
 \chi_m\chi_n=\chi_{mn},\qquad H\chi_n=(\log n)\chi_n ,
\]
where $v_p(n)$ counts the factors $p$ in $n$. In particular $\chi_1=1$. Rotate only the circle of $p=5$. The inputs $\chi_2$ and $\chi_3$ stay fixed while $\chi_5$ moves. This is why a rule commuting with every independent rotation cannot send those two inputs to $\chi_5$. The same character argument occurs for the nine-point square in \cite{Tone}.

In the lattice model each positive integer occurs at exactly one level, with many possible directions. With normalised Haar measure, $U\chi_n=h_n$ extends from finite sums to a unitary map from the closed span of the $\chi_n$, $n\ge1$, onto the positive shell space. It matches the logarithmic spectra,
\begin{equation}\label{intertwine}
 UH=(\log N)U,\qquad U^{-1}SU\,\chi_n=\chi_{n+1}.
\end{equation}
Here $N$ is restricted to positive levels. The constant prime mode goes to $h_1$, while $h_0$ belongs to the extra level zero. On pure modes, if $D_kh_n=h_{kn}$ for $k\ge1$, then $D_kS=S^kD_k$. This dilation acts on levels. Multiplication by one fixed board of level $k$ need not carry the uniform distribution on $\la_n$ to the uniform distribution on $\la_{kn}$.

\subsection*{Two ways of counting}
In \eqref{intertwine} the number is a level. The construction uses a whole shell, and the matching of energies presupposes $T_p=\log p$ in a common unit. It requires no search for the next largest energy, but the averaging is global. The prime circles alone do not prescribe this extra geometry. A simple test is a deformation of the periods. Change only $T_5$ to $\log(27/5)$. Matching this energy would require a shell of level $27/5$. There is none.

On a line of starts the number has a different meaning. It is the displacement $k$ from $x_0$, once the sign of $r$ is chosen. Now the successor is the single translation $x\mapsto x+r$. Even multiplication can be read in this coordinate. For $u=kr$ and $v=\ell r$, with $k,\ell\in\Z$,
\begin{equation}\label{oneline}
 u+v=(k+\ell)r,\qquad
 \frac{(u\star v)\star r}{q(r)}=k\ell r .
\end{equation}
Indeed, cyclic symmetry in \eqref{area} gives $B((r\star r)\star r,z)=B(r\star r,r\star z)=q(r)B(r,z)$ by polarisation. Thus \eqref{oneline} holds with the displayed parentheses. This identity is a property of symmetric composition. The seven moves select the line on which to use it.

We began by asking how two arrows could give both five and six. Their lengths were enough for the product. For the sum we needed to know the angle between them. To add one indefinitely on the shells we had to forget the direction after every step. Yet if we remember all seven steps, in their exact order, they leave one direction completely free.
\section*{What is known and what is new}
The twelve idempotents, the description of $E_8$ on nine points and the integrality of the Okubo product are taken from \cite{CM,Nine}. The identity \eqref{comp} is the composition law, and Proposition~\ref{two} is a consequence of it and of the theorem of Lagrange. To our knowledge the bound of seven steps in Theorem~\ref{seven}, the line of starts in Theorem~\ref{line}, the count \eqref{thetaeq} and the contrast between the nilpotent operator and its compression in Theorem~\ref{shift} are not in the literature, although a precedent cannot be excluded. As for the primes, nothing is claimed beyond the reading of Euler's product in \eqref{dir}.

\section*{Conclusions and future developments}
In this work we asked for a single space in which the same two arrows give both the sum and the product of two numbers, and we found it in the $E_8$ lattice with the Okubo product. The surprise is what happens when one tries to add one again and again: a walk of right angles made with the twelve idempotents stops within seven steps, while the average over the shells never stops. The seven steps, taken in their order, leave exactly one direction free, and along it the levels are $1+3k^2$.

Several questions remain open. It would be interesting to know what happens to the walks if all the $240$ roots are allowed in place of the twelve idempotents, and which part of the picture survives for the lattices attached to the affine planes of larger prime order, where the composition law is lost. It would also be desirable to know the growth of the weights $w_n$ in \eqref{weight} and the spectral properties of the shift that they define.

\section*{Checks and sources}The proofs above use the integral Okubo model and the classical four-square theorem. The accompanying computation uses integer coordinates $3x$ and supplies independent checks of the examples and of the path count. In particular it tests the idempotent equation on all $240$ roots and evaluates $x\star y$ and $y\star x$ directly from \eqref{area}.

A first enumeration starts from every board of level at most four and branches at every legal line, without applying a cutoff to later moves. Its results are given below.
\begin{center}
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}rrrrr@{}}\toprule
Initial level & Boards & Starts with seven moves & Walks per such start & Total walks\\\midrule
$0$&$1$&$0$& --- &$0$\\
$1$&$240$&$216$&$1\,890$&$408\,240$\\
$2$&$2\,160$&$0$& --- &$0$\\
$3$&$6\,720$&$0$& --- &$0$\\
$4$&$17\,520$&$1\,296$&$630$&$816\,480$\\\bottomrule
\end{tabular}
\end{center}
At level one the single class has three zeros. At level four it has only one. This explains the different numbers of walks per start.

A second enumeration works with four triples of readings, testing membership in $\la$ as it combines them. It checks \eqref{thetaeq} through level $301$. The script \texttt{verify.py} and the file \texttt{shell\_counts.csv}, provided as ancillary files, give all counts, including the shorter walks. The finite computations are checks on the proofs and make no claim of priority.

\section*{Use of Generative AI}
This draft was developed, checked and polished with the aid of Claude Opus 5.6 and OpenAI Codex following the specific requests of the Author.

\end{document}